\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\DeclareMathOperator{\Ex}{Ex}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Coind}{Coind}
\newcommand{\coarse}{\mathcal F}
\newcommand{\bbF}{\mathbb F}

\title{Finite-index transfer and a sharp criterion\\for realizing coarse extensions}
\author{An Ju}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Drinfeld introduced a coarse extension category that records conjugacy
fibres, powers and subgroup extensions modulo coinvariants. His
full-faithfulness theorem for finite cyclic-Sylow action images imposes
an additional normalizer hypothesis for essential surjectivity.
We prove a finite-index transfer principle for arbitrary objects of
the coarse category: if the restriction to a subgroup of index \(n\)
is represented by a genuine extension, then the \(n\)-fold Baer sum
of the object is represented by a genuine extension. The coefficient
module can be any abelian group. The proof constructs an actual
transfer extension from arrays on cosets and compares the subgroup
laws \emph{after} the coefficient norm. This removes the additional
normalizer hypothesis by a signed B\'ezout argument on Sylow indices.
A second construction gives an abstract coarse object with no genuine
realization over every elementary abelian plane. Inflation and a
coarse induction construction propagate these examples. Thus, already
for essential surjectivity alone, the universal finite-group criterion
is exactly that all Sylow subgroups be cyclic, even on finite faithful
coefficient modules.
\end{abstract}

\section{Statement and scope}

The ordinary extension groupoid \(\Ex(G,A)\), for a group \(G\) and a
discrete abelian \(G\)-module \(A\), has as morphisms isomorphisms
of extensions inducing the identity on \(G,A\), modulo conjugation by
\(A\). In \cite[\S C.2]{drinfeld}, Drinfeld associates to each extension
its coarse conjugacy and power data, together with central extensions
over all subgroups. Denote the resulting target groupoid by
\(\Ex'(G,A)\) and the functor by \(\coarse\).

Drinfeld's Proposition C.2.3(a) proves full faithfulness if the action
image \(\Delta=\operatorname{im}(G\to\Aut A)\) is finite and all its
Sylow subgroups are cyclic. Part (b) proves equivalence with the
additional sufficient assumption that the normalizers of two nested
nontrivial \(p\)-subgroups of \(\Delta\) coincide. We retain the original
category, including the subgroup group laws. The result below removes
the additional assumption.

\begin{theorem}[Finite-index transfer]\label{thm:transfer}
Let \(G\) be arbitrary, \(A\) any abelian \(G\)-module, and
\(H\leq G\) of finite index \(n\).
Let \(S\) be an object of \(\Ex'(G,A)\).
If its restriction to \(H\) is isomorphic to the coarse object of a
genuine extension of \(H\) by \(A\), then the \(n\)-fold Baer sum
\(nS\) is isomorphic to the coarse object of a genuine extension
of \(G\) by \(A\).
\end{theorem}

In particular the object \(S\) need not initially come from an
extension. This is a statement about essential images, not only
about lifting a morphism between two existing extensions.

\begin{corollary}\label{cor:equiv}
If the action image \(\Delta\) is finite and all its Sylow subgroups are
cyclic, then \(\coarse:\Ex(G,A)\to\Ex'(G,A)\) is an equivalence.
\end{corollary}

\begin{samepage}
\begin{corollary}\label{cor:sharp}
For a finite group \(G\), the following are equivalent:\begin{enumerate}
\item all Sylow subgroups of \(G\) are cyclic;
\item \(\coarse\) is an equivalence for every abelian \(G\)-module;
\item \(\coarse\) is essentially surjective for every abelian \(G\)-module;
\item \(\coarse\) is essentially surjective for every finite faithful abelian \(G\)-module.
\end{enumerate}
\end{corollary}
\end{samepage}

The classical ingredients are ordinary transfer, Drinfeld's cyclic-action
case, and the Burnside basis theorem. Our main steps are the transfer
of a genuinely arbitrary coarse object, in particular the comparison of
its central subgroup laws, and the construction and propagation of
objects outside the essential image. We use no divisibility or
invertibility of the index in the coefficient group. All claims concern
abstract groups and modules; no arithmetic realization of the negative
examples is asserted. The necessity is stronger than the separate,
classical failure-of-faithfulness obstruction from local first
cohomology.

\section{Coarse data and ordinary transfer}

Write
\[
 A(g)=A/(g-1)A,\qquad A(U)=A/\sum_{u\in U}(u-1)A
 \quad(U\leq G).
\]
We recall explicitly the structures from \cite[\S C.2.2]{drinfeld}
used in the proof. An object \(S\) has a fibre \(S_g\) over \(g\in G\)
which is a torsor under \(A(g)\). The conjugation action of \(G\)
on \(S\) is compatible with its coefficient action on \(A\).
There are compatible positive power maps \(P_r:S_g\to S_{g^r}\);
they commute with conjugation, compose by multiplication of the
exponents and are affine with the norm
\[
 N_{g,r}:A(g)\longrightarrow A(g^r),\qquad
 a\longmapsto\sum_{j=0}^{r-1}g^j a.
\]
For each subgroup \(U\), the fibres over \(U\) taken modulo the
further coefficient differences form a central extension
\[
 1\longrightarrow A(U)\longrightarrow S(U)\longrightarrow U
 \longrightarrow 1.
\]
The \(U\)-conjugations and powers induced on this central extension
are its actual group operations. When \(kUk^{-1}\subset V\), conjugation
by \(k\) followed by inclusion induces a homomorphism
\(S(U)\to S(V)\), on the kernel given by \(a\mapsto ka\) modulo the
target differences. In particular the action of \(g\) on \(S_g\)
is trivial: take \(U=\langle g\rangle\), for which the quotient
of the fibre is unchanged. These structures, including all the
subgroup group laws, are exactly the data of the defining conditions
(i)--(vi) of Drinfeld's category.

If \(E\) is a genuine extension, the coarse fibre over \(g\) is
the quotient of \(E_g\) by conjugation by \(A\). Conjugating any lift
of \(g\) by \(A\) changes it by \((g-1)A\) (up to sign), explaining
the torsor under \(A(g)\). The central group \(E(U)\) is the pushout
of \(E|_U\) by \(A\to A(U)\).

Coarse objects admit Baer sums: take contracted sums of the
coefficient torsors with their induced operations, and the ordinary
Baer sums of the central subgroup extensions. These constructions
respect the defining conditions by additivity of their coefficient
maps. Inverses are obtained by negating the coefficients and the
split object is the identity. The functor \(\coarse\) respects these
sums, as follows directly by taking fibres of the usual fibre product
of extensions and pushing out the kernel by addition. In a repeated
sum there is a diagonal map \(x\mapsto [x,\ldots,x]\) from a fibre of
\(S\) to the corresponding fibre of \(nS\), affine with multiplier
\(n\). We do not assume that this diagonal map is surjective.

Let \(E_H\) be a genuine extension representing \(S|_H\), with a
specified coarse isomorphism. Fix representatives \(t_b\) for the
left coset space \(X=G/H\), with \(t_H=1\), and write
\[
 h(g,b)=t_{gb}^{-1}gt_b\in H .
\]
The identity \(h(gu,b)=h(g,ub)h(u,b)\) gives the ordinary
coinduced array extension \(E^\uparrow\) of \(G\) by
\(C=\Coind_H^G(A|_H)\). Its fibre over \(g\) consists of arrays
\(v=(v_b)_{b\in X}\) with \(v_b\in E_H\) above \(h(g,b)\), and
\begin{equation}\label{eq:arrays}
 (vw)_b=v_{ub}w_b \qquad(w\text{ above }u).
\end{equation}
This is a group: associativity is componentwise, and an inverse
is obtained by inverting the appropriate reindexed edges.
Its kernel action is
\[
 (g c)_{gb}=h(g,b)c_b .
\]
We use additive notation for the kernel, multiplicative notation for
lifts. Under the change of coordinates \(c_b\mapsto t_b c_b\) the
action is the ordinary permuted coordinate action together with the
global coefficient action. The equivariant norm
\[
 N:C\longrightarrow A,\qquad N(c)=\sum_{b\in X}t_b c_b
\]
gives a genuine transfer extension \(E^{\mathrm{tr}}\) by pushout.
It is the array extension modulo the kernel of \(N\), which is normal;
\(N\) is surjective. This is the elementary extension realization of
ordinary restriction/corestriction (cf.\ \cite[Ch. XII, \S\S9--10]{ce}).

\section{Comparing the coarse fibres}

For \(x\in S_g\), prescribe an array \(v\) over \(g\) as follows.
For each cycle of the permutation of \(X\) induced by \(g\), starting
at \(b\) and of length \(l\), require its loop product
\begin{equation}\label{eq:loop}
 v_{g^{l-1}b}\cdots v_b
\end{equation}
to belong to the \(A\)-conjugacy orbit in \(E_H\) represented by
\begin{equation}\label{eq:prescribe}
 t_b^{-1}\cdot P_l(x)\ \in\ S_{t_b^{-1}g^lt_b}.
\end{equation}
The last component lies in \(H\), so the specified isomorphism for
\(S|_H\) supplies this actual orbit. Here the dot denotes the conjugation
action on the coarse object, not multiplication in a hypothetical
extension of \(G\).

The prescription is independent of cycle start: moving the start
from \(b\) to \(gb\) conjugates the loop by a lift of \(h(g,b)\).
The corresponding conjugation of \eqref{eq:prescribe} agrees because
\(g\) fixes \(x\) and commutes with its powers. The prescribed arrays
exist, since one may choose all but one edge of each cycle and then
choose a desired loop product, solving for the closing edge. They
form one \(C\)-conjugacy orbit: to relate two arrays \(v,w\), select
a conjugator \(c_b\in A\) at the starting vertex conjugating their
loop products; the equations
\(w_b=c_{gb}v_bc_b^{-1}\) uniquely determine the remaining
conjugators on the cycle and their consistency is precisely the
loop relation.

Let \(\phi_g(x)\) be the coarse fibre point of \(E^{\mathrm{tr}}\)
obtained by sending this array through the norm pushout. The point
is well-defined, since a \(C\)-conjugacy becomes an \(A\)-conjugacy.

\begin{lemma}\label{lem:fibres}
The maps \(\phi_g\) are affine with scalar \(n\) on \(A(g)\).
They induce torsor isomorphisms from the fibres of \(nS\) to those of
\(\coarse(E^{\mathrm{tr}})\), respecting conjugation and every positive
power operation.
\end{lemma}

\begin{proof}
Translate \(x\) by the class of \(a\in A\). Its prescribed loop at
a length-\(l\) cycle translates by
\(t_b^{-1}\sum_{j=0}^{l-1}g^ja\). The constant diagonal element of
\(C\) in the changed coordinates is \(c_b=t_b^{-1}a\).
Left translation of an array by this kernel element inserts
\(c_{gb}\) at the edge \(b\). Collecting these translated coefficients
around the loop gives exactly
\(t_b^{-1}\sum_{j=0}^{l-1}g^ja\).
Thus translation by the diagonal element implements the change in
the prescription, and its norm is \(na\). This proves
\(\phi_g(x+a)=\phi_g(x)+na\) in the target torsor \(A(g)\).
It uniquely extends to an affine isomorphism from the \(n\)-fold
contracted sum of the source torsor: choose a diagonal basepoint,
then extend equivariantly under \(A(g)\).
No cancellation by \(n\) is involved.

Conjugate an array by any lift of \(k\in G\) in \(E^\uparrow\).
The cycles are transported by \(k:X\to X\), and the loops are
conjugated by edges over \(h(k,b)\in H\). The defining orbit then
matches the prescription for \(k\cdot x\), since
\(h(k,b)=t_{kb}^{-1}kt_b\). Passing to the genuine norm extension
gives its correct conjugation operation.

For the \(r\)-th power of the array, each old cycle of length \(l\)
decomposes into \(\gcd(l,r)\) cycles of length \(l/\gcd(l,r)\).
The new loop is the old loop raised to \(r/\gcd(l,r)\), with
the appropriate starting point. This agrees with the prescription
for \(P_r(x)\) by composition of power maps and conjugation
compatibility. These equalities on diagonal basepoints give the
equalities on contracted sums, since the coefficient action and
the affine norm of each map are the same in source and target.
\end{proof}

\section{Verification of the subgroup group law}

The fibre isomorphisms are not enough: a coarse object contains
\emph{actual central group laws} on all subgroup quotients.
We now check this remaining requirement, after the genuine norm
pushout. In particular we never infer multiplication in a smaller
coinvariant group merely from multiplication in a larger one.

Fix \(U\leq G\) and write \(B=A(U)\) and \(D=S(U)\).
This is an actual central extension given in the abstract data.
The central group \(E^{\mathrm{tr}}(U)\) is obtained by pushing
\(E^\uparrow|_U\) out by \(C\xrightarrow{N}A\to B\).

Decompose \(X\) into \(U\)-orbits. Fix one orbit \(Y\), basepoint
\(a\), stabilizer \(U_a\), and choose \(u_b\in U\) taking \(a\) to
\(b\in Y\), with \(u_a=1\). Put
\[
 H_a=t_a^{-1}U_a t_a,\qquad
 \tau_b=t_b^{-1}u_b t_a\in H .
\]
Choose lifts \(p_b\in E_H\) of \(\tau_b\), with \(p_a=1\).
There is an actual extension homomorphism
\begin{equation}\label{eq:fa}
 f_a:E_H|_{H_a}\longrightarrow D|_{U_a}.
\end{equation}
Indeed first use its central-coinvariant quotient, identify
that with \(S(H_a)\) by the coarse isomorphism on \(H\), and
then use the coarse conjugation/inclusion homomorphism into \(S(U)\).
On bases this map is \(k\mapsto t_a k t_a^{-1}\);
on kernels it is \(c\mapsto t_a c\bmod B\). This uses condition
(vi) in Drinfeld's definition, which supplies exactly this
homomorphism. It does not require any original noncentral
extension above \(U\).

For an array \(v\) over \(u\in U\) form the new edges
\begin{equation}\label{eq:transport}
 w_b=f_a(p_{ub}^{-1}v_b p_b),\qquad b\in Y.
\end{equation}
Their components are \(u_{ub}^{-1}u u_b\in U_a\).
Thus they form the ordinary array extension of \(U\) induced from
\(D|_{U_a}\) with the path representatives \(u_b\). Its kernel
is \(B^Y\) with permutation action because \(D\) is central.
The map \eqref{eq:transport} is a homomorphism over \(U\):
path lifts cancel when edges are multiplied, by
\eqref{eq:arrays}.

Pass on each orbit to the sum pushout of this new array extension,
with kernel \(B\), and take the Baer sum of the resulting extensions
over \(U\) for all its orbits. Call this genuine central extension
\(D'\). The homomorphism just constructed from \(E^\uparrow|_U\)
to \(D'\) induces on kernel elements
\[
 c_b\longmapsto t_a\tau_b^{-1}c_b
   =u_b^{-1}t_b c_b \equiv t_b c_b\pmod B.
\]
Summing over all edges and orbits is exactly \(N(c)\bmod B\).
Hence we have a homomorphism
\begin{equation}\label{eq:isocentral}
 E^{\mathrm{tr}}(U)\longrightarrow D'
\end{equation}
fixing kernel \(B\) and quotient \(U\), and therefore an
isomorphism (it is bijective on each fibre). This is the point
at which the norm is essential.

In the genuine central extension \(D\), choose lifts \(T_b\) of
\(u_b\), with \(T_a=1\) for each orbit. There is a homomorphism
from \(D\) to its associated orbit-array extension given by
\begin{equation}\label{eq:ordinary}
 z\longmapsto (T_{ub}^{-1}zT_b)_{b\in Y}
 \qquad(z\in D\text{ over }u).
\end{equation}
The products telescope; its kernel map is constant across \(Y\),
by centrality. After the sum pushouts and the Baer sum over
the orbits, it gives \(D\to D'\) taking a kernel element to \(n\)
times itself.

It remains to compare this homomorphism with the already
defined coarse fibre map, since agreement merely on extension
classes would not suffice. Take \(s\in S_u\), with image \(z\in D\).
Choose an array over \(u\) with the prescribed loops from
Section 3. At a length-\(l\) cycle starting at \(b\in Y\), its
transported loop \eqref{eq:transport} is
\[
 f_a\big(p_b^{-1}(v_{u^{l-1}b}\cdots v_b)p_b\big).
\]
The defining coarse orbit is transported by \(\tau_b^{-1}\), then
\(t_a\); its image in \(D\) is precisely the image of
\(u_b^{-1}\cdot P_l(s)\), because
\[
 t_a\tau_b^{-1}t_b^{-1}=u_b^{-1}.
\]
The compatibility of powers and conjugation with the genuine
central group \(D\) identifies this image with
\(T_b^{-1}z^lT_b\). This is an equality of actual elements:
the central kernel acts trivially by conjugation in \(D\).
On the other hand, the loop product of the array
\eqref{eq:ordinary} is the same element \(T_b^{-1}z^lT_b\),
by telescoping. Two arrays with the same loop products are
conjugate by the array kernel \(B^Y\), by the cycle argument
of Section 3. They become equal in the sum pushout, which is
central over \(U\).

This holds on every orbit, so the genuine homomorphism \(D\to D'\)
just constructed agrees, via \eqref{eq:isocentral}, with the map
on subgroup fibres induced by \(\phi\). In particular \(\phi\)
descends to the actual homomorphism \(D\to E^{\mathrm{tr}}(U)\)
with kernel multiplier \(n\). Equivalently it induces a group
isomorphism from the \(n\)-fold Baer sum of \(D\) to
\(E^{\mathrm{tr}}(U)\). Explicitly, a tuple \((z_1,\ldots,z_n)\)
in a common fibre can be written \(z_i=a_i z\), \(a_i\in B\);
its image is \((\sum_i a_i)\phi(z)\).
A new choice of \(z\) changes the two terms by opposite amounts
because the multiplier is \(n\). This gives a well-defined,
multiplicative map bijective in each contracted-sum fibre.
It is the fibre isomorphism of Lemma~\ref{lem:fibres} followed
by subgroup quotient.

As \(U\) was arbitrary, all the subgroup group laws are preserved.
With Lemma~\ref{lem:fibres}, this proves
\(nS\simeq\coarse(E^{\mathrm{tr}})\), hence
Theorem~\ref{thm:transfer}. \(\square\)

\section{Removing the normalizer hypothesis}

\begin{proof}[Proof of Corollary~\ref{cor:equiv}]
The proof of transfer only used finiteness of \(X=G/H\); in particular
each permutation cycle is finite even if \(g\in G\) has infinite
order. Let \(P\leq\Delta\) run over the Sylow subgroups of its
finite action image and take \(H_P\) to be their preimages in
\(G\). Their indices are \([\Delta:P]\).
Every \(P\) is cyclic, so Drinfeld's Proposition C.2.3(b)
already applies to \(H_P\) acting on \(A\): all subgroups of its
action image \(P\) have normalizer \(P\).
Thus \(S|_{H_P}\) is represented by an actual extension.
Theorem~\ref{thm:transfer} shows that \([\Delta:P]S\) is represented
by an actual transfer extension for each \(P\).

The greatest common divisor of the indices \([\Delta:P]\) is
one, so an integral B\'ezout combination of the resulting genuine
extensions, using Baer-sum inverses for negative coefficients,
has coarse object isomorphic to \(S\). For trivial \(\Delta\) use
Drinfeld's original proposition directly. We obtain essential
surjectivity, while full faithfulness is the existing part (a)
of that proposition.
\end{proof}

The removal is a strict relaxation of the stated sufficient
hypotheses. For example let
\[
 \Delta=\langle a,b:a^3=b^4=1,\ bab^{-1}=a^{-1}\rangle
       \simeq C_3\rtimes C_4 .
\]
Both Sylow subgroups are cyclic. But \(\langle b^2\rangle\)
is central, whereas \(\langle b\rangle\) has normalizer only
\(\langle b\rangle\): conjugation by any nontrivial element
of \(\langle a\rangle\) sends \(b\) outside \(\langle b\rangle\).
Thus the nested nontrivial 2-subgroups
\(\langle b^2\rangle\subset\langle b\rangle\) have different
normalizers. Corollary~\ref{cor:equiv} applies to any module
with this action image, including faithful finite modules.
No new finite-group classification is asserted here.

\section{Coarse objects without genuine realizations}

We prove the essential-surjectivity converse itself, not merely a
failure to lift a prescribed morphism. For a prime \(p\), put
\(V=\bbF_p x\oplus\bbF_p y\), \(G=(V,+)\), \(z=x+y\), and
\(A=\bbF_p f\oplus V\). Let \(g\in G\) act by \(f\mapsto f+g\),
fixing \(V\) pointwise. This is a faithful action and
\((g-1)A=\bbF_p g\) for \(g\ne0\).

\begin{lemma}\label{lem:plane}
For every prime \(p\) there exists an object of \(\Ex'(V,A)\)
outside the essential image of \(\coarse\).
\end{lemma}

\begin{proof}
For every line \(L\subset V\) choose a generator \(t_L\),
including \(x,y,z\) on their respective lines. Take the genuine
extension of \(L\) by \(A\) with generator \(T_L\) acting as
\(t_L\) and \(p\)-th power zero in the additive kernel, except
that \(T_{\langle z\rangle}^{p}=x\). These extensions exist:
start with \(A\rtimes\mathbb Z\) for this action and identify the
\(p\)-th power with the assigned, invariant kernel element.
The resulting quotient has the stated kernel and base, as the
relation projects to \(p\mathbb Z\) and is central.

Take the cyclic coarse object of each of these genuine extensions,
identifying their identity fibres with \(A\). At a nonzero
\(g=i t_L\), \(1\leq i<p\), take the orbit of \(T_L^i\) as the
chosen basepoint. Let \(G\) act on these fibres by its coefficient
action fixing the chosen basepoints, and use the actual cyclic
power maps on each line. Conjugation and powers are compatible:
every element of \(G\) commutes with the line action, fixes the
assigned power and so acts on the line extension fixing \(T_L\).
For elements of \(L\) this agrees with its conjugation action
on the coarse fibres. The sole additional subgroup law is over
\(G\) itself: choose the split central extension by \(A(G)=A/V\),
with those chosen points as section. Every projection from a line's
central quotient to it respects the law because the only carry
in the chosen lifts is the assigned power, which belongs to \(V\).
Conjugation and powers on this quotient are therefore the split
ones, including powers landing in the identity fibre. All
conjugated inclusions respect the laws by the same argument.
We have constructed the entire coarse object, not unrelated
power assignments on distinct generators of the same line.

Suppose a genuine extension realizes it. Choose lifts \(X,Y\) of
the prescribed orbits over \(x,y\). Their \(p\)-th powers are one.
Since conjugation by \(x\), respectively \(y\), fixes the
prescribed orbit of \(Y\), respectively \(X\), their commutator
belongs to both \((y-1)A\) and \((x-1)A\). The intersection is zero,
so \(X,Y\) commute. All lifts of \(z\) have the form \(aXY\) and
their \(p\)-th powers in \(A\) belong to \(N_z A\), for
\(N_z=1+z+\cdots+z^{p-1}\) acting on the module.
Writing \(z=1+(z-1)\) as an operator, with \((z-1)^2=0\),
gives \(N_z=0\) for odd \(p\), and \(N_z=z-1\) for \(p=2\).
Thus the image is zero or \(\bbF_2z\), respectively.
It cannot contain \(x\), the required \(p\)-th power of a lift
in the prescribed orbit of \(z\). Contradiction.
\end{proof}

\begin{lemma}[Inflation]\label{lem:inflate}
Let \(\pi:B\twoheadrightarrow G\) be surjective; give \(A\) the
inflated action. Any coarse object on \(G\) inflates to one on \(B\).
If the inflated object has a genuine realization, the original
object does also.
\end{lemma}
\begin{proof}
Over \(b\) use the fibre over \(\pi(b)\); the operations inflate and
the central law over \(U\leq B\) is the pullback of the law over
\(\pi(U)\). In particular \(A(U)=A(\pi(U))\).
If a genuine \(B\)-extension realizes this data, write \(K=\ker\pi\).
Above \(k\in K\) take the orbit corresponding to the identity
origin in \(S_1\); since \(k\) acts trivially it is a singleton
orbit in the extension, hence specifies an actual lift. The
central law on \(K\) makes these lifts a subgroup projecting
isomorphically to \(K\). Conjugation compatibility makes it
normal. Divide the extension by this subgroup, retaining \(A\).
For \(b\) and \(bk\) the chosen lift of \(k\) transports the
prescribed orbits compatibly: the central law for \(\langle b,k\rangle\)
is the one pulled back from \(\langle\pi(b)\rangle\), and its
coefficient coinvariants are exactly \(A(\pi(b))\), the original
fibre coefficient group. Thus the quotient identifies the
correct fibres and their operations. For subgroup laws take the
full preimages of subgroups of \(G\) and divide by the same
chosen lifts; the inflated law descends to the specified law.
The quotient realizes the original object.
\end{proof}

To pass from a subgroup to a larger group we require a genuinely
coarse version of coinduction. Ordinary coinduction of genuine
extensions alone would not give the negative direction.

\begin{lemma}[Coarse induction]\label{lem:coind}
Let \(H\leq G\) have finite index and \(A_0\) be an abelian
\(H\)-module. Every object \(S\) of \(\Ex'(H,A_0)\) induces an
object of \(\Ex'(G,\Coind_H^G A_0)\). A genuine realization of the
induced object would give one of \(S\).
\end{lemma}
\begin{proof}
As before let \(X=G/H\), with representatives \(t_b\). At \(b\in X\)
write \(G_b=t_bHt_b^{-1}\) and \(A_b,S^b\) for the transported
module and coarse object on \(G_b\). For \(g\in G\) the transport
from \(b\) to \(gb\) uses \(h(g,b)=t_{gb}^{-1}gt_b\) acting on
the original coefficients and coarse data, so these transports
compose strictly. The coefficient module \(C=\prod_b A_b\)
with permutation and transport action is coinduced. Define
the fibre \(Y_g\) to be the product over \(g\)-cycles in \(X\) of
\[
 S^b_{g^l},
\]
one start \(b\) per cycle of length \(l\); changing start uses
the given transport. This is consistent because \(g^l\) fixes
its own coarse fibre. Transporting and adding coefficients
around each cycle identifies
\(C(g)=C/(g-1)C\) with the product of the groups
\(A_b/(g^l-1)A_b\), so \(Y_g\) is a torsor under \(C(g)\).
Conjugation transports cycles and factors.

For a positive \(r\)-th power, an old cycle of length \(l\)
splits into \(d=\gcd(l,r)\) new cycles. On each new cycle take
the old coarse point transported to its start and apply its
\(r/d\)-th power, with target \((g^r)^{l/d}\).
Composition is successive cycle subdivision and composition
of powers on \(S\). To check norm-affinity, it suffices by
additivity to start with a coefficient supported at a selected
old basepoint \(b\). In the new cycle at \(g^s b\), \(0\le s<d\),
the terms of \(1+g+\cdots+g^{r-1}\) contributing to it are
the \(g^j\) with \(j\equiv s\bmod d\). Transporting to \(g^s b\)
by steps of \(g^r\) replaces each corresponding exponent by
\(s+k l\), modulo \(r l/d\). The residues \(k\bmod r/d\) exhaust
all possibilities once, since \(l/d\) is coprime to \(r/d\).
Thus the new coefficient is exactly the norm of \(g^l\) of
length \(r/d\), after transport, as required. Conjugation
commutes with this subdivision.

We construct the central group law over each \(U\leq G\).
For a \(U\)-orbit \(Y\) with base \(a\), write
\(U_a=U\cap G_a\), \(B_a=A_a(U_a)\), and choose paths \(u_b\in U\)
from \(a\) to \(b\in Y\). The coarse datum \(S^a\) supplies
an actual central extension \(D_a=S^a(U_a)\).
Form the ordinary array extension of \(U\) whose edges over \(u\)
are lifts in \(D_a\) of \(u_{ub}^{-1}u u_b\).
Push out its kernel \(B_a^Y\) by the sum map to \(B_a\).
Take the fibre product over \(U\) of these extensions for all
orbits \(Y\). This is a central extension with kernel
\(\prod_a B_a=C(U)\), the last identification by ordinary
transport and sum on each orbit.

Identify its fibre over \(u\in U\) with the further
coinvariant torsor from \(Y_u\) as follows. Transport each coarse
label at the start \(b\) of a length-\(l\) \(u\)-cycle
by \(u_b^{-1}\), then project into the actual \(D_a\) over
\(u_b^{-1}u^lu_b\). Choose edges in the \(D_a\)-array extension
whose loop product equals this element. This is possible
by the closing-edge construction. Different choices differ
by central factors with zero sum around each cycle; their
images in the sum pushout agree. Changing cycle start cyclically
conjugates its prescribed loop by a lift in \(D_a\), which
gives the same array class. Thus the resulting map is well-defined.
Its affine coefficient map is exactly \(C(u)\to C(U)\), by
transport and sum around cycles. This map is surjective, so the
induced map on the further coinvariant torsors is bijective.
Transport the actual central group law along this identification.

We verify all compatibility and choice issues. Changing a path
to \(u_b d_b\) with \(d_b\in U_a\) transforms an array edge
by left multiplication by a lift of \(d_{ub}^{-1}\) and
right multiplication by a lift of \(d_b\), with consistent
inverse choices. This is a group isomorphism by telescoping,
and transports loop products by exactly the corresponding
conjugation. It fixes the coefficient quotient. Changing base
\(a\) to \(a'\) along a path \(p\in U\) transports \(D_a\)
by conjugation to \(D_{a'}\), replaces \(u_b\) by \(u_bp^{-1}\),
and uses the preceding path independence (one may renormalize
the base path). Consequently the law is independent of choices.
External conjugation by \(g\in G\) transports all orbits,
paths, subgroup data and loop labels by \(g\). For internal
conjugation by \(u\in U\), the loop of an array conjugated by
a lift of \(u\) is the earlier loop conjugated by its corresponding
\(u\)-edge. This agrees with the coarse transport action after the
central projection. Powers likewise agree by the cycle-subdivision
formula, now for actual array powers. These verify the conjugation
and power requirements on the central laws.

Finally let \(W\leq U\). Refine a \(U\)-orbit \(Y\) into \(W\)-orbits
\(O\) with bases \(b_O\); choose \(v_b\in W\) carrying \(b_O\) to
\(b\in O\), and \(p_O\in U\) carrying \(a\) to \(b_O\).
By independence choose the \(U\)-paths to be \(u_b=v_b p_O\).
For \(w\in W\), the \(U\)-edge component is
\[
 u_{wb}^{-1}wu_b=p_O^{-1}(v_{wb}^{-1}wv_b)p_O.
\]
Consequently the genuine central extension of \(W_{b_O}\) from
the \(W\)-law maps homomorphically into \(D_a\) by transport
through \(p_O^{-1}\) and inclusion (condition (vi)).
Apply this map to each edge and concatenate across the \(W\)-orbits.
It respects array multiplication and sends sums on kernel
coordinates to the given projection \(C(W)\to C(U)\).
It therefore descends through the sum pushouts. The loop products
are exactly the prescribed \(U\)-loops because
\(u_b^{-1}=p_O^{-1}v_b^{-1}\).
The resulting actual homomorphism is the required quotient map
on the coarse fibres. This proves compatibility for inclusions
and, with the preceding external conjugation, for all conjugated
inclusions. All axioms (i)--(vi) are now verified.

Restrict the induced object back to \(H\) and push out by
evaluation \(C|_H\to A_0\) at \(H\in X\).
For every \(U\leq H\) that coset is a singleton orbit, and all
the constructions on that factor reduce to the original data
of \(S\). In particular the pushout coarse object is isomorphic
to \(S\), respecting its central laws as well. If a genuine
extension realizes the induced object, restrict and push it out
by this coefficient map; the result realizes \(S\). 
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
The implications from cyclic Sylows to equivalence and to
universal essential surjectivity are Corollary~\ref{cor:equiv}
and the fact that all action images of a finite group with cyclic
Sylows again have cyclic Sylows. Conversely let \(P\) be a
noncyclic Sylow \(p\)-subgroup of \(G\). By the Burnside basis
theorem its Frattini quotient has a quotient \(C_p^2\).
Lemmas~\ref{lem:plane} and \ref{lem:inflate} give a missing coarse
object for \(P\), and Lemma~\ref{lem:coind} gives one for \(G\).
All modules involved are finite. If necessary, make the action
faithful by adjoining a finite faithful regular permutation
module and taking the product with its split coarse object
(fibrewise products, and fibre products of central subgroup
extensions over the base). Projection to the first coefficient
summand preserves genuine realizability, so the product cannot
lift either. Thus condition (4) fails when a Sylow is noncyclic.
\end{proof}

The same inflation reflection applies to any prescribed quotient
of an arbitrary group onto a finite bad action group, when allowed
to vary the pulled-back coefficient module. This conclusion is
about the existence of missing abstract objects. In particular
even \(C_2^2\) has a counterexample to universal essential
surjectivity; a classification of universal \emph{fullness}
is logically separate. A locally trivial first cohomology
class may witness failure of faithfulness without any missing
object (cf.\ \cite[Remark C.2.4]{drinfeld} and
\cite[Remark 3.6]{dz}); the present negative construction
instead gives a missing object independently of that phenomenon.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT and Codex tools were used extensively for literature
searches, formulation of the results, development of proofs,
drafting, and revision. The mathematical arguments and text were
generated primarily by AI. Separate AI-assisted checks are not
human peer review or formal proof verification.


\begin{thebibliography}{9}
\bibitem{drinfeld}
V. Drinfeld, \emph{On the pro-semisimple completion of the fundamental
group of a smooth variety over a finite field},
Adv. Math. \textbf{327} (2018), 708--788;
\href{https://arxiv.org/abs/1509.06059}{arXiv:1509.06059}, especially
Appendix C, Proposition C.2.3 and Remark C.2.5.

\bibitem{ce}
H. Cartan and S. Eilenberg, \emph{Homological Algebra},
Princeton University Press, 1956, Ch. XII, \S\S 9--10.

\bibitem{dz}
R. Dvornicich and U. Zannier, \emph{Local-global divisibility of rational
points in some commutative algebraic groups},
Bull. Soc. Math. France \textbf{129} (2001), 317--338,
Remark 3.6.
\end{thebibliography}
\end{document}